\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=25mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{pine}{HTML}{006453}
\definecolor{ink}{HTML}{122F35}
\usepackage[colorlinks=true,allcolors=pine,pdfencoding=auto,
 pdftitle={Computing the Frankl-completeness threshold for linear set systems},
 pdfauthor={Shenhao Huang},pdfsubject={Research draft, version 1. Primarily AI-generated, without independent human peer review.},
 pdfkeywords={Frankl-completeness, union-closed sets, linear systems, average degree, superadditive functions, linear programming, Lean}]{hyperref}
\fancypagestyle{first}{\fancyhead{}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\rev}{4dae46b2d95d8808e1bd28dad5875a4a81df3027c6b1a202bc14c7fad6ac5402}
\newcommand{\src}[2]{\href{https://github.com/shenhuang343/frankl/blob/\rev/#1}{#2}}
\newcommand{\tree}{\href{https://github.com/shenhuang343/frankl/tree/\rev}{source tree}}
\newcommand{\sid}[1]{\src{formal/Frankl/#1.lean}{\texttt{#1}}}
\newcommand{\ep}{\varnothing}
\newcommand{\F}{\mathcal F}
\newcommand{\Pp}{\mathcal P}
\newcommand{\one}{\mathbf 1}
\newcommand{\bbQ}{\mathbb Q}

\newcommand{\ceil}[1]{\lceil #1\rceil}
\begin{document}
\thispagestyle{first}
\noindent{\sffamily\small\bfseries\color{pine} EXTREMAL SET THEORY \quad / \quad RESEARCH PREPRINT \quad / \quad v1}
\par\medskip
\noindent{\color{ink}\LARGE\bfseries Computing the Frankl-completeness threshold\\[3pt]for linear set systems}\par\medskip
\noindent\href{https://orcid.org/0009-0009-0442-9959}{\textbf{Shenhao Huang}}
\hfill 29 December 2026\par\medskip
\hrule
\begin{abstract}
A set system is Frankl-complete if every union-closed extension has
a point of the original support in at least half its members.
We study the supremum of the average degrees of linear systems of
$k$-sets that fail this property. For every $k\ge3$ the supremum is
the minimum cap of a single nonnegative superadditive function on the
open unit interval subject to inequalities on one edge at a time.
The main step allows the weight of a point to vary independently
between its occurrences without changing the supremum.
We give finite rational linear programs with an explicit error bound
uniform in the system size, proving computability to any prescribed
absolute precision. For triples we determine the optimum at every
grid denominator. The grid values converge to $4/3$ but can decrease
when the denominator increases.
\end{abstract}
\noindent{\small\textbf{Status.} Primarily AI-generated with OpenAI Codex.
No independent human peer review. Section~\ref{sec:checks} describes the
scope of the Lean proofs and numerical checks.}
\par\medskip\hrule

\section{The question and the two main theorems}

A system $\Pp$ consists of $m>0$ distinct finite sets called edges.
Its support $V=\bigcup\Pp$ has $n$ points. A finite family $\F$ of
finite sets is a \emph{union-closed extension} if it contains all
edges and the union of every two of its members. It may use points
outside $V$. We call $\Pp$ \emph{Frankl-complete} (FC) if each such
extension has a point in $V$ occurring in at least half its members.
An extension witnessing failure can have very frequent points outside
$V$. The general union-closed sets conjecture remains open.

Fix $k\ge3$. We consider \emph{linear} systems, in which two distinct
edges meet in at most one point, with all edges of size $k$.
Our parameter is
\[
 \tau_k=\sup\{km/n:\Pp\text{ is a non-FC linear system of }k\text{-sets}\}.
\]
It concerns systems of arbitrary finite size. A mean degree greater
than $\tau_k$ guarantees FC. We need no convention about whether the
supremum can occur in the defining set.

Poonen's criterion \cite{poonen,errata} and Pulaj's cutting planes
\cite{pulaj} address the decision problem for a fixed system.
For linear systems, Long \cite{linear} obtained a local weight
criterion with a polynomial-size linear program, the sufficient
mean degree $(2^{k-1}-1)/(k-1)$, and the sharp triple bound.
The later classification in \cite{triples} covers arbitrary systems of
triples. The present problem asks for a single certificate that
controls \emph{all} finite linear systems at a given uniformity.
We develop the arguments in the
\src{fc/shares.md}{price} and \src{fc/computable.md}{integer approximation}
notes of \cite{project}.

Write $r=k-1$, $D_j=2^j-1$, $D=D_r$ and $U=D/r$.
A \emph{row} of length $2\le h\le k$ has positive real weights
$y_1,\ldots,y_h$ and a nonempty choice
$S_i\subseteq\{1,\ldots,h\}\setminus\{i\}$ at every position.
The \emph{share} of position $i$ is
\begin{equation}\label{eq:share}
 t_i=\frac{\sum_{j\in S_i}y_j}{D_{|S_i|}y_i}.
\end{equation}
We use only rows with $t_i<1$ at each position. A row of length
two is impossible since its two shares would have product one.

\begin{theorem}[One function]\label{thm:one}
The number $\tau_k$ is the minimum $v\ge0$ for which a function
$\phi:(0,1)\to[0,v]$ satisfies
\begin{align}
 \phi(x+y)&\ge \phi(x)+\phi(y)
   &&(x,y>0,\ x+y<1),\label{eq:super}\\
 \sum_{i=1}^k\phi(t_i)&\ge k
   &&(\text{every row of length } k).\label{eq:row}
\end{align}
One may require right continuity. Equivalently, test all row lengths
$2\le h\le k$ with the same right hand side $k$.
\end{theorem}

Here is the finite counterpart. Fix a denominator $M\ge2$.
A list $e=(a_1,\ldots,a_h)$ of labels from $\{1,\ldots,M-1\}$ is
\emph{admissible} if a row of length $h$ has $Mt_i\le a_i$ at every
position. Let $G_k(M)$ be the minimum in the following program
with $M$ real variables.
\begin{equation}\label{eq:grid}
\begin{array}{ll}
 \text{minimize} & v\\
 \text{subject to} & p_a\ge0\quad(1\le a<M),\qquad p_{M-1}\le v,\\
 & p_a+p_b\le p_{a+b}\quad(a,b\ge1,\ a+b<M),\\
 & \sum_{i=1}^{h}p_{a_i}\ge k\quad(\text{all admissible lists},\ 2\le h\le k).
\end{array}
\end{equation}

\begin{theorem}[Uniform approximation]\label{thm:two}
Let $Q=\operatorname{lcm}(D_1,\ldots,D_r)$. Given an integer $a\ge2$,
put
\[
 s=a\ceil{\log_2 a},\qquad B=(s+1)(3Q)^s D^{s+1+ka}.
\]
Then for every $M\ge DQB$,
\begin{equation}\label{eq:err}
 G_k(M)\le\tau_k\le G_k(M)+\frac{U+2k}{a}.
\end{equation}
The LP \eqref{eq:grid} can be constructed using rational arithmetic.
In particular $\tau_k$ is computable uniformly in $k$.
\end{theorem}

For absolute error at most a positive rational $\epsilon$, take
$a=\max(2,\ceil{(U+2k)/\epsilon})$. The sufficient cutoff is large.
At fixed $k$, the program at $M=DQB$ has size $\exp(O_k(a\log a))$.
For triples, much smaller grids can be exact. Section~\ref{sec:triple}
shows that $G_3(61)=4/3$, $G_3(62)=9/7$ and $G_3(M)=4/3$ for all
$M\ge87$. Both the infinite and finite prices are useful because of
a distinction between two roles of point weights. They determine
shares locally on an edge, but contributions from different edges
compete for capacity at a point. We first separate these roles.

\section{From an extension to strict inequalities}\label{sec:strict}

For nonnegative weights $b$ on $V$, write $b(S)=\sum_{j\in S}b_j$ and put
\[
 B_i(X;b)=\min_{\ep\ne S\subseteq X\setminus\{i\}}
                  \frac{b(S)}{D_{|S|}},\qquad
 T_i(b)=\sum_{X\ni i} B_i(X;b).
\]
We give the local reduction, following Long \cite[Theorem~1]{linear},
to specify the strictness needed in the later constructions.

\begin{lemma}[Strict potential]\label{lem:strict}
A linear system is non-FC if and only if there is a vector $b>0$
with $T_i(b)<b_i$ for every $i$.
Equivalently, for each incidence one can choose a nonempty
$S_{Xi}\subseteq X\setminus\{i\}$ such that
\begin{equation}\label{eq:strict}
 \sum_{X\ni i} \frac{b(S_{Xi})}{D_{|S_{Xi}|}}<b_i\qquad(i\in V).
\end{equation}
\end{lemma}

\begin{proof}
First suppose $f\ge0$, $\sum_i f_i=1$, and $f_i\le T_i(f)$ everywhere.
We recall Long's charging argument giving FC.
Choose $0\le c_{Xi}\le B_i(X;f)$ with $\sum_{X\ni i}c_{Xi}=f_i$.
In an extension, pair sets differing only at $i$. For an unpaired
set $A$ missing $i$, send each charge $c_{Xi}$ to a minimal extension
member $Y$ with $A\cup\{i\}\subseteq Y\subseteq A\cup X$. Such a member
exists by union closure. Its difference $P=Y\setminus A$ has at least
two points, all in $X$. We show that all charges arriving at $Y$ can
be paid by the weights of its unpaired occurrences.

On $Y$, write $u\preceq v$ if every extension member contained in $Y$
that contains $u$ also contains $v$. Collapse equivalence classes to
obtain a partial order. The difference $P$ is downward closed since
$A$ is a member. Also $i\preceq v$ for $v\in P$, since otherwise the
union with $A$ of a member witnessing failure gives a smaller candidate
for $Y$. The class $C$ of $i$ is therefore minimal, and every point of
$P$ has $C$ as the unique minimal class below it. Let $R_C$ consist of
the points of $V\cap Y$ with this property. These sets are disjoint,
and $C\subseteq P\subseteq X\cap R_C$. For $j\in R_C$, if some member
of $C$ differs from $j$ then $Y\setminus\{j\}$ is absent, so $j$ pays
as an unpaired occurrence.

Write $b'=|C|$, $W=X\cap R_C$, $h=|W|$. For fixed $X,i,Y$, each
choice of $P$ specifies $A$. If $b'=1$, at most $D_{h-1}$ charges
arrive, with total at most $f(W\setminus\{i\})$ when $h\ge2$ and none
when $h=1$. The sets $W\setminus\{i\}$ are disjoint over $X\ni i$.
If $b'\ge2$, at most one edge $X$ contains $C$. For each $i\in C$,
there are at most $2^{h-b'}$ charges. Take a cyclic permutation $\pi$
of $C$ with one cycle. The two choices $W\setminus\{i\}$ and
$\{\pi(i)\}$ yield
\[
 2^{h-1} c_{Xi}\le f(W)-f_i+f_{\pi(i)}.
\]
Thus the total for $C$ is at most $b'2^{1-b'} f(W)\le f(W)$.
This proves the payment claim. Summation shows that the weighted
occurrences are at least the weighted omissions, so a point in $V$
occurs at least half the time.

Consequently, in a non-FC system no such $f$ exists. To get
simultaneous strict inequalities, on the probability simplex apply
Brouwer's fixed point theorem to
\[
 x\longmapsto\frac{T(x)+\delta\one}{\sum_i T_i(x)+n\delta}
 \qquad(\delta>0).
\]
This is continuous since each minimum is finite. At a fixed point $b$
we have $b>0$ and $T(b)+\delta\one=\lambda b$. If along a sequence
$\delta\downarrow0$ the multipliers were at least one, a limit point
of the fixed points would satisfy $f\le T(f)$. Thus for small $\delta$
we obtain the desired $T(b)<b$.

Conversely suppose \eqref{eq:strict} holds. No $f$ as above exists,
since at a positive maximum of $f_i/b_i$ monotonicity and homogeneity
give $T_i(f)<f_i$. For completeness we explain how infeasibility gives
an extension. For any $i$ and any choices $S_{Xi}$ at $i$, let
$\mathcal H$ consist of all subsets of $V$ omitting $i$ and those
containing $i$ and some whole $S_{Xi}$. It is union-closed and contains
the system. Put $\beta_j(\mathcal H)=2|\{A\in\mathcal H:j\in A\}|-|\mathcal H|$.
The choices lie in disjoint sets by linearity. If $L$ counts the
deleted subsets of $V$, then $L>0$ and
\[
 \frac{\beta(\mathcal H)}{L}
 =-e_i+\sum_{X\ni i}\frac{\one_{S_{Xi}}}{D_{|S_{Xi}|}},
\]
where $e_i$ is the coordinate vector. Indeed on each block of size $s$
the deleted sets use all $D_s$ proper subsets equally often, and there
is one extra proper subset omitting any specified element.

The minimum dot product of a probability vector $f$ with these
vectors over all choices and centers is $\min_i(T_i(f)-f_i)$.
Its maximum is strictly negative by compactness. Finite minimax gives
a convex combination of the vectors strictly negative in every
coordinate. Absorb the positive denominators, approximate the
coefficients by nonnegative rationals, and clear denominators.
We obtain a list $\mathcal H_1,\ldots,\mathcal H_l$ whose total balance
is strictly negative. Repeat the list until $l\ge2$ and this still
holds after adding the balance of the union closure $\mathcal A$ of
$\Pp\cup\{\ep\}$. On $l$ new points $Z=\{z_1,\ldots,z_l\}$ use
$\mathcal A$ with empty exterior trace, $\mathcal H_j$ with trace
$Z\setminus\{z_j\}$, and $2^V$ with trace $Z$. These layers are
union-closed together since $\mathcal A\subseteq\mathcal H_j$ and
distinct nontrivial proper traces used here unite to $Z$. The final
layer has zero balance on $V$, giving the required witness.
\end{proof}

\subsection{A universal bound on the mean}

In any row with all shares below one, no minimum charge can use a
singleton. Indeed write $B_i=\min_S y(S)/D_{|S|}<y_i$. If
$B_i=y_j$, take a minimizing set $S_j$ at $j$. If it contains $i$,
replace $i$ by $j$ to get a cheaper offer at $i$, since $y_i>y_j$
and $B_j<y_j$. Otherwise $S_j\cup\{j\}$ gives a cheaper offer
since $D_{|S_j|}+1\le D_{|S_j|+1}$.

\begin{lemma}[Long's mean bound, strict case]\label{lem:mean}
Every non-FC linear system of $k$-sets satisfies $km/n<U$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:strict} it suffices to prove
$D\sum_i B_i/y_i\ge r(r+1)$ on each edge with $y_i=b_i$.
Then summing the shares over all edges gives at least $mkr/D$
and strictly less than $n$.
We include the argument of \cite[Section~3]{linear} for the relevant
case. Sort $y_1\le\cdots\le y_k$. Let $s$ be the smallest size used by
any minimizer on this edge, so $2\le s\le r$. Put $q=s+1$ and
$A=\sum_{i\le s} y_i$. Then
\[
 B_q=A/D_s,\qquad D B_i+y_i\ge D B_q+y_q\quad (i\le s).
\]
Indeed for fixed size use the smallest available weights. Move the
center of a minimizing size-$s$ offer to $q$. If it was at least $q$,
the numerator at $s$ is unchanged and higher-size numerators can only
increase. For a center $i<q$ all numerators at sizes at least $s$
drop by $y_q-y_i$, giving the largest quotient drop at $s$. A
smaller size cannot win at $q$ by definition of $s$. Moving back to
any $i\le s$ increases the minimizing-size numerator there, relative
to $q$ at that same size, by $y_q-y_i$.

With $R=D/D_s$, Cauchy's inequality and the arithmetic-geometric
mean inequality give
\[
 D\sum_i B_i/y_i
 \ \ge\ (RA+y_q)s^2/A+RA/y_q-s
 \ \ge\ s^2R+2s\sqrt R-s.
\]
At $r=s$ this is $s(s+1)$. At $r=s+1$ it dominates $r(r+1)$ by
$R>2$ for $s\ge3$, and by $R=7/3$ for $s=2$. Each subsequent increment
of $r$ more than doubles $R$. The bound grows by at least
$s^2 2^{r-s}\ge2(r+1)$, starting at $r=s+1$ and then by induction.
\end{proof}

A single $k$-set has a strict potential with all weights one, since
$r<D$. Thus $1\le\tau_k\le U$.

\section{Separating occurrences of a point}\label{sec:tables}

An \emph{independent table} has $m$ rows of lengths between $2$ and $k$
as in \eqref{eq:share} and $n>0$ points. Each position has an owner
among the points. An owner may repeat within a row, and two positions
with the same owner may have different weights. The total share at
every point must be strictly less than one. Unused points are allowed.
The value is $km/n$ even if some rows are short. We allow $m=0$, of
value zero. A \emph{common-weight table} has a single positive real
weight per point used at all its positions.

\begin{proposition}[Independent weights]\label{prop:independent}
The supremum of table values is $\tau_k$ for both kinds of tables.
\end{proposition}
\begin{proof}
A non-FC linear system with its potential and choices from
Lemma~\ref{lem:strict} is a common-weight table, using its points
as owners. We prove two converse comparisons, both for suprema.

\smallskip
\noindent\emph{A common-weight table gives linear systems.}
Start with a nonempty table and take $L$ disjoint copies. Pad every
row to length $k$ using one common extra owner for all padding positions
across all copies. Each new position chooses a single original position
of its row. Keep all old choices and assign the extra owner more weight
than the sum of all charges made to it. This works because none of the
new charges depends on that weight.

Let $I$ index the individual positions after padding and take the
finite group $A=(\mathbb Z/3\mathbb Z)^I$ with basis vectors $e_j$.
Replace every point and row by copies indexed by $A$. Position $j$
of row copy $(X,g)$ now has owner
\[
             (v_j,g+e_j),
\]
where $v_j$ was its owner before this replacement. Each point copy
receives exactly one copy of each position of its original point.
All comparisons therefore persist. Each row has distinct owners.
If an ordered pair of distinct points is shared by two rows, then
$e_i-e_j=e_{i'}-e_{j'}$ for two pairs of distinct positions. The two
nonzero coordinates and their signs force $i=i'$ and $j=j'$. These
indices already specify the original row, and then its group labels
coincide as well. The new system is linear with distinct edges.
By Lemma~\ref{lem:strict} it is non-FC on its support. It has $|A|Lm$
edges and uses at most $|A|(Ln+1)$ points, so
\[
                  \tau_k\ge\frac{kLm}{Ln+1}.
\]
Let $L$ tend to infinity.

\smallskip
\noindent\emph{An independent table gives common weights.}
Let $w_1,\ldots,w_d$ be the distinct positive weights used in a nonempty
table. For $N\ge1$, take row copies indexed by
$z\in\{0,\ldots,N-1\}^d$ and point copies indexed by
$x\in\{0,\ldots,N\}^d$. Every point in layer $x$ gets the weight
\[
                  g(x)=\prod_{\nu=1}^d w_\nu^{x_\nu}.
\]
A position of weight $w_\nu$ and owner $p$ in layer $z$ is assigned
to $(p,z+e_\nu)$, now with ordinary integer coordinate vectors.
Its new weight $g(z+e_\nu)=g(z)w_\nu$ scales with the same factor
$g(z)$ as the rest of its row. Thus all shares remain unchanged.
For each original position, injectivity of translation means at most
one copy reaches any fixed point copy. The strict capacity inequalities
survive. The first comparison now gives
\[
              \tau_k\ge\frac{km}{n}\left(\frac{N}{N+1}\right)^d .
\]
Letting $N$ tend to infinity proves the claim.
\end{proof}

The first replacement removes unwanted intersections. The second
loses a boundary layer of points in exchange for independent weights.
Neither comparison requires a table to be realizable with its
original number of points.

\subsection{Reducing the number of paid positions}

For rounding later, it is essential that one point cannot be
charged an unbounded number of times. We may enforce this by
changing the individual rows without reducing their number.

\begin{lemma}[Share reduction]\label{lem:reduce}
In each row of length $h$, choose minimizing sets $S_i$ as in
Section~\ref{sec:strict}. Keep precisely the positions in
$\bigcup_i S_i$ and retain their choices. At least two positions
remain, and each surviving share is strictly greater than
$1/D_{h-1}$. No share has increased. In particular a point of the
resulting table owns at most $D-1$ positions.
\end{lemma}
\begin{proof}
Put $l=h-1\ge2$. Let $i\in S_j$, $s=|S_j|$ and $p=|S_i|$.
By minimality at $j$, deleting $i$ yields
\[
              y_i\le(D_s-D_{s-1})B_j=2^{s-1}B_j .
\]
Here $s\ge2$ by the singleton argument. If $j\notin S_i$, then $S_i$
is available at $j$, so $B_j\le B_i$ and $y_i<D_l B_i$.
Otherwise $S_i\setminus\{j\}$ is available at $j$, giving
\[
        D_p B_i\ge y_j+D_{p-1}B_j>2^{p-1}B_j.
\]
Since $D_u/2^{u-1}$ increases in $u$, we have
$2^{s-1}D_p\le2^{p-1}D_l$. Again $y_i<D_l B_i$.
Every surviving position keeps its entire minimizing choice, so the
result is a row and pays at most the original shares. The claim
follows from $D_l\le D$ and strict point capacities.
\end{proof}

\section{A finite dual and a scalar minimum}\label{sec:dual}
We interpret the program \eqref{eq:grid} by rounding the independent
shares.

\begin{proposition}\label{prop:grid}
$G_k(M)$ equals the maximum table value under the additional
restriction at each point $v$ that
\begin{equation}\label{eq:rounded}
        \sum_{\text{positions owned by } v}\ceil{Mt_i}\le M-1 .
\end{equation}
In particular $G_k(M)\le\tau_k$.
\end{proposition}
\begin{proof}
Let $\mathcal E$ consist of the admissible lists of labels. Let
$\mathcal C$ consist of multisets of labels of sum at most $M-1$,
including the empty multiset. Write $N_e(a)$ for the number of
occurrences of label $a$ in $e$ and use the same notation for
multisets. Form the finite program
\[
\begin{array}{ll}
 \text{maximize}& k\sum_{e\in\mathcal E} u_e\\
 \text{subject to} &
 u_e,z_c\ge0,\qquad \sum_{c\in\mathcal C}z_c=1,\\[2pt]
 &\displaystyle\sum_{e\in\mathcal E} N_e(a)u_e\le
                   \sum_{c\in\mathcal C} N_c(a)z_c\qquad(1\le a<M).
\end{array}
\]
Rounding each share up to a label and counting the resulting rows and
point multisets, divided by $n$, gives a feasible solution.
Conversely take a rational solution and clear denominators by a factor
$n$. Use $nz_c$ points with capacity list $c$ and $nu_e$ copies
of row $e$ with any witnessing weights and choices. For each label,
match the corresponding row positions injectively into the available
occurrences at points. The ceilings of the realized shares are no
larger than the assigned labels, proving \eqref{eq:rounded}. This
matching need not synchronize any weights because the table is
independent. The program is feasible using the empty multiset and
bounded since $\sum_e u_e\le M-1$. A rational optimum exists.

The ordinary LP dual minimizes $v$ with nonnegative label prices
$p_a$, the row inequalities in \eqref{eq:grid}, and a cap
$\sum_{a\in c}p_a\le v$ for each $c\in\mathcal C$ counted with
multiplicity. Replace $p_a$ by
\[
        p'_a=\max_{c:\,\sum_{j\in c}j\le a}\ \sum_{j\in c}p_j .
\]
Singletons show $p'_a\ge p_a$, and concatenation proves
superadditivity. Also $p'_{M-1}\le v$. Conversely, superadditivity
and nonnegativity imply monotonicity, hence every solution of
\eqref{eq:grid} satisfies all point caps. Finite LP duality proves
the equality. Apply Proposition~\ref{prop:independent} for the bound.
\end{proof}

\subsection{Constructing the constraints}\label{sec:construct}
For a fixed list and fixed choices, admissibility is the feasibility
of the rational linear inequalities
\[
       y_i\ge1,\qquad a_iD_{|S_i|}y_i\ge M\sum_{j\in S_i}y_j .
\]
The lower bounds follow by scaling. There are only finitely many
choices, depending on $k$. Sort each list. For fixed first $h-1$
labels one needs only the smallest feasible last label, since prices
are nondecreasing. Feasibility is monotone in the last label, allowing
binary search. Thus \eqref{eq:grid} needs $O(M^2)$ pair constraints
and $O_k(M^{k-1})$ row constraints, generated by
$O_k(M^{k-1}\log M)$ feasibility tests in at most $k$ variables.
This directly gives a finite rational LP without an oracle.

Two reductions explain the implementation. If some
$a_i\le M/D_{h-1}$, Lemma~\ref{lem:reduce} deletes that position and
leaves a shorter admissible list. Its constraint implies the original
one since prices are nonnegative. Apply this repeatedly if needed.
Also sort the weights in increasing order. If $y_i\le y_j$, any
offer for $i$ gives one at $j$ of no greater cost by replacing $j$
with $i$ if necessary. Thus $B_i/y_i\ge B_j/y_j$. Assign the largest
labels to the largest minimum shares, using the smallest other weights
at each chosen size. This sorted assignment is feasible whenever a
matching of labels to these shares exists, by sorting both lists.
Testing the resulting choices without imposing weight order is safe.
Any solution still witnesses admissibility.

\subsection{Passage to real shares}

\begin{proof}[Proof of Theorem~\ref{thm:one}]
A nonnegative superadditive function is nondecreasing.
If its cap is $v$, then $l\phi(x)\le v$ for every positive integer
$l$ with $lx<1$, so $\phi(x)\to0$ as $x\downarrow0$.
Pad any shorter row to length $k$ by adding positions of weight
tending to infinity, each choosing one original position. The old
shares are unchanged, and every new share tends to zero. The row
inequality follows by taking the limit. For any independent table,
sum prices by rows to obtain at least $km$. Sum by points and use
superadditivity and the strict capacity to get at most $nv$.
Proposition~\ref{prop:independent} yields $\tau_k\le v$.

Conversely put $v=\tau_k$ and consider the compact product
$[0,v]^{\bbQ\cap(0,1)}$. Seek prices $p(q)$ satisfying superadditivity
on the rationals and the inequality $\sum_i p(q_i)\ge k$ for every
row of any allowed length and every rational choice $1>q_i\ge t_i$.
These conditions are closed. Each finite subsystem has a common
denominator $M\ge2$, and hence a solution by
Proposition~\ref{prop:grid}. Indeed take $p(a/M)=p_a$ from
\eqref{eq:grid} and extend arbitrarily on unused coordinates.
Compactness gives simultaneous rational-label prices.

Define
\[
 \phi(x)=\inf\{p(q):x<q<1,\ q\in\bbQ\}.
\]
It is nondecreasing and right-continuous, since every rational strictly
above $x$ remains above all sufficiently close right neighbours.
If $1>q>x+y$ is rational, choose rational $q_1>x$, $q_2>y$ with
$q_1+q_2=q$. Then $p(q)\ge\phi(x)+\phi(y)$. Taking the infimum proves
\eqref{eq:super}. Approximate the shares of each row independently
from above by rational labels. Taking infima preserves the row
inequality, proving attainment with the stated regularity.
\end{proof}

The compactness argument by itself supplies no numerical rate.
The next step gives a quantitative margin for the strict capacities.

\section{A bounded integer potential}\label{sec:integer}

Let $L_k(B)$ denote the supremum of values of common-weight tables with
integer weights in $[1,B]$. It is a lower bound on $\tau_k$ by
Proposition~\ref{prop:independent}. We prove a complementary inequality
that does not depend on the number of points in a system.

\begin{proposition}\label{prop:integer}
For the parameters of Theorem~\ref{thm:two},
\[
          L_k(B)\le \tau_k\le L_k(B)+(U+2k)/a.
\]
\end{proposition}
\begin{proof}
Fix a non-FC system with $m$ edges and $n$ points. We will keep
the $n$ points and delete at most $m/a+2n/a$ edges. Positions of
a surviving edge may be dropped to make a shorter row. It is
important here that a short row still contributes $k$ to the numerator
of the table value.

\paragraph{Control of the weight range.}
Normalize a strict potential \eqref{eq:strict} by $\min b_i=1$.
Let the integer $h_i\ge0$ be given by $D^{h_i}\le b_i<D^{h_i+1}$.
A selected point $j\in S_{Xi}$ satisfies $b_j<Db_i$ and hence
$h_j\le h_i+1$. Put $\ell=ka$. For a shift $u\in\{0,\ldots,\ell-1\}$
partition points into bands indexed by
$v_i=\lfloor(h_i+u)/\ell\rfloor$.
Delete every edge with some $h_i+u\equiv\ell-1\pmod\ell$.
Each incidence causes deletion at one shift. Since there are $km$
incidences, some shift deletes at most $m/a$ edges.

Fix such a shift. In each surviving edge retain the positions in its
lowest occupied band. Every choice made by these positions stays
within the band. It cannot cross upwards by the one-step estimate
and the deletion, and the row has no lower point. In particular
at least two positions survive. Now replace $b_i$ by
$y_i=b_iD^{u-\ell v_i}$. This scales each retained charge by the
same factor as its owner's weight, while discarded positions make
no charges. Thus all inequalities remain strict and
\[
                   1\le y_i\le H,\qquad H=D^{ka}.
\]

\paragraph{A matrix of charges.}
Let $A$ be the nonnegative $n$ by $n$ matrix such that each position
of owner $i$ contributes $1/D_{|S_{Xi}|}$ to entry $A_{ij}$ for every
$j\in S_{Xi}$. Then $Ay<y$, the matrix $QA$ is integral, and each
positive entry of $A$ is at least $1/D$. For each $i$ let $T_i^*$
be the set of points reachable in at most $s$ steps from $i$, including
$i$ itself, with a step $p\to q$ whenever $A_{pq}>0$.
We will arrange a quantitative slack somewhere in each $T_i^*$.

\paragraph{Large reachable sets.}
There is a set $Z$ of at most $2n/a$ points meeting every $T_i^*$
of size greater than $s$. Select each point independently with
probability $1/a$, then add $i$ if its large set was missed.
The expected size is at most
\[
        n/a+n(1-1/a)^s\le 2n/a,
\]
using $(1-1/a)^a\le1/2$ and $s=a\ceil{\log_2 a}$.
For each $j\in Z$ with a nonzero row of $A$, mark one table row
charging $j$. Delete all marked table rows, obtaining a charge matrix
$N\le A$. Then $y_j-(Ny)_j\ge1/D$ for all $j\in Z$, including those
with an initially zero matrix row.

\paragraph{Small reachable sets.}
If $d=|T_i^*|\le s$, then $T_i^*$ is closed under outgoing steps.
Otherwise a shortest path to the exterior has length at least $s+1$
and at least $s+1$ distinct vertices before its endpoint. Restrict
to the $d$ points and put $Y=\operatorname{diag}(y)$ on this set.
The matrix $R=Y^{-1}(I-A)Y$ has strictly positive row sums,
nonpositive off-diagonal entries and diagonal entries at most one.
Hence it is strictly diagonally dominant and nonsingular. Its
determinant equals that of the restricted $I-A$, so
$|\det R|\ge Q^{-d}$.

At least one row sum of $R$ is at least $(3Q)^{-d}$.
Otherwise replace its first column by $(3Q)^d R\one$.
By multilinearity this makes the absolute determinant at least $3^d$.
Before replacement every row has squared norm at most two, since
the absolute off-diagonal sum is less than the diagonal.
After replacement each row has squared norm at most three. Hadamard's
bound contradicts the determinant lower bound. Thus some $j\in T_i^*$
satisfies
\[
       y_j-(Ny)_j\ge y_j-(Ay)_j\ge y_j(3Q)^{-d}\ge(3Q)^{-s}.
\]

\paragraph{Transmission along the original paths.}
In every $T_i^*$ there is now a $j$ with
$y_j-(Ny)_j\ge(3Q)^{-s}/D$. Put $g_l=y-N^l y$ for $l\ge0$.
These vectors are nonnegative and coordinatewise nondecreasing in $l$,
since $Ny\le y$. Moreover
\[
        g_{l+1}-Ag_l=(y-Ay)+(A-N)N^l y\ge0.
\]
Using $A$ in this estimate is essential because a path may traverse
a deleted incidence. If the path from $i$ to $j$ has length $d'\le s$,
then
\[
 (g_{s+1})_i\ge (A^{d'}g_1)_i
         \ge D^{-s}(3Q)^{-s}/D=1/C,\qquad C=(3Q)^sD^{s+1}.
\]
Set $x=C\sum_{l=0}^s N^l y$. We have $1\le x_i\le C(s+1)H=B$
and $x-Nx=Cg_{s+1}\ge\one$. Thus $w_i=\lfloor x_i\rfloor$ satisfies
\[
                       Nw\le Nx\le x-\one<w.
\]
The strict inequalities now hold with bounded positive integers.

\paragraph{Cost of deletion.}
The $m'$ remaining rows and the original $n$ points form a table
counted in $L_k(B)$. By Lemma~\ref{lem:mean},
\[
  \frac{km}{n}\le\frac{km'}{n}+\frac{km/n+2k}{a}
         \le L_k(B)+\frac{U+2k}{a}.
\]
Taking the supremum proves the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:two}]
Apply Lemma~\ref{lem:reduce} once to any table counted in $L_k(B)$.
The shares now charged at a point of weight $w$ are multiples of
$1/(Qw)$. Strict capacity leaves unused share at least $1/(Qw)$.
Rounding shares upwards to multiples of $1/M$ adds less than $D/M$
in total because fewer than $D$ positions remain there. For every
$M\ge DQB$ the resulting total is still strictly less than one.
This is \eqref{eq:rounded}, so
\[
               L_k(B)\le G_k(M)\le\tau_k .
\]
Proposition~\ref{prop:integer} proves \eqref{eq:err}.
The finite enumeration in Section~\ref{sec:construct} and exact rational
linear programming give the algorithm.
\end{proof}

\subsection{A second finite linear program}\label{sec:network}

The proof also gives a direct way to compute $L_k(B)$, with no need
to enumerate general incidence systems. For every sorted list of
$2$ to $k$ weights in $\{1,\ldots,B\}$ choose least charges. For each
position store a pair $(w,c)$ of its weight and its least charge
times $Q$. This is a positive integer cost, obtained by trying the
smallest other weights of each possible choice size. Discard lists
with any $c\ge Qw$. For each retained list $e$ let $u_e\ge0$ be
its multiplicity per point.

For every $w$ use a directed network of states
$0,\ldots,Qw-1$. Allow nonnegative mass $z_w$ to enter state zero
with $\sum_w z_w=1$, and let flow stop at any state. For each pair
$(w,c)$ occurring on a retained list use arcs $i\to i+c$ wherever
$i+c<Qw$. Balance input and output at each state including stopped
flow. For each pair $(w,c)$ require the total flow on its arcs to
equal $\sum_e u_e N_e(w,c)$ with $N_e$ the multiplicity of that pair.
Maximize $k\sum_e u_e$.

An integer-weight table can adopt minimizing choices and send the
charges on each point along a path in any order. Divide by the number
of points to obtain feasibility. Conversely the networks are acyclic,
so total arc flow is bounded by $QB$, bounding the objective.
A rational optimum exists since the empty table is feasible. Clear
denominators and split the integral flow into unit paths. Give each
path one point of its network weight, and match its arcs to positions
on copies of lists by arbitrary bijections preserving the pairs.
This realizes the optimum with common weights, proving that the
program has value $L_k(B)$. There are $O(Q^2B^3)$ arcs and
$O_k(B^k)$ possible lists. This network is an alternative to the
price grid, with a different finite parameter.

\section{Triples at every resolution}\label{sec:triple}

The values of both finite programs can be given explicitly for
$k=3$. These computations illustrate how optimizing integer point
weights differs from rounding their shares. The limiting value
$\tau_3=4/3$ agrees with Long's results \cite{linear,triples}.

\subsection{Integer weights}

\begin{proposition}\label{prop:L3}
For positive integer $B$,
\[
 L_3(B)=
 \begin{cases}
 1&1\le B\le2,\\
 6/5&3\le B\le6,\\
 9/7&7\le B\le26,\\
 4/3&B\ge27 .
 \end{cases}
\]
\end{proposition}

\begin{proof}
For each $d=1,2,3,4$ take $d$ consecutive triples in the given
list of $2d+1$ point weights, starting at positions $1,3,\ldots,2d-1$.
Use both other points at each position. The last column is the
smallest residual $3w-\sum c$ over the points, where $c$ is the sum
of the two other weights in an incident triple.
\begin{center}
\begin{tabular}{@{}clcc@{}}
\toprule
$d$ & Point weights & $3d/(2d+1)$ & Minimum residual\\
\midrule
1 & $1,1,1$ & $1$ & 1\\
2 & $2,2,3,2,2$ & $6/5$ & 1\\
3 & $4,4,7,5,7,4,4$ & $9/7$ & 1\\
4 & $12,12,23,17,27,17,23,12,12$ & $4/3$ & 1\\
\bottomrule
\end{tabular}
\end{center}
All capacities are therefore strict. The maximum weights give the
claimed lower bounds at the left endpoints.

For upper bounds, minimize the charges. By the singleton argument
every position uses both others. If the weights are $u\le v\le w$,
then $v+w<3u$ and $w<2u$. At every position with weight $x$ and
other-weight sum $c$ we have $x<c<3x$. Thus each point can take
at most two positions. Call a position \emph{single} if $c\ge2x-1$.
No other position can be placed at its point since an additional
charge would cost at least $x+1$. Each triple has a single since
the sums of the $c$'s equal twice the sums of the $x$'s.
For $B\le2$ all positions are single.

For $B\le6$ a triple cannot have two nonsingles. If it did, these
would include the two largest weights, giving $u+w\le2v-2$.
Hence $v\ge u+2$ and $2v\le v+w\le3u-1$. This implies $u\ge5$
and $v\ge7$. Charging two units for a single and one otherwise
therefore costs at least five per triple and at most two per point.

For $B\le26$ charge a single three units. Charge each nonsingle
two units if $5c\ge7x+11$ and one otherwise. Two positions costing
two units each at a point imply $5(3x-1)\ge14x+22$ and $x\ge27$,
which is impossible. A row having two nonsingles pays two units
for each of them. Indeed let $T$ be the sum of its weights. For
either nonsingle, the other nonsingle has weight at least $(T+2)/3$
and the third position has weight at least $(T+1)/4$. So
$c\ge(7T+11)/12$, exactly the two-unit condition. The charge is
at least seven per triple and at most three per point.

Finally the following rule needs no bound or integrality on weights.
For a minimized share $t=c/(3x)$ charge respectively $1,2,3,4$
units on
\[
 (1/3,4/9),\quad [4/9,5/9),\quad [5/9,2/3),\quad [2/3,1).
\]
Two shares at a point sum to less than one, so the point pays at
most four units. On every triple $\sum_i(1+3t_i)^{-1}=1$ since the
summands are fractions of total weight. If the sorted charges summed
to at most eight they would be bounded coordinatewise by one of
$(1,3,4)$, $(2,2,4)$, $(2,3,3)$. The corresponding strict lower bounds
for that sum of fractions are
\[
           3/7+1/3+1/4,\qquad 3/8+3/8+1/4,\qquad 3/8+2/3.
\]
All are at least one, a contradiction. Every triple costs at least
nine. Summing the charges in both ways yields all four bounds and,
by Proposition~\ref{prop:independent}, the claimed limiting value.
\end{proof}

\subsection{The grid optimum}

A triple of labels $x,y,z$ is admissible exactly when
\begin{equation}\label{eq:test}
       \frac{M}{M+3x}+\frac{M}{M+3y}+\frac{M}{M+3z}\le1.
\end{equation}
Indeed after minimizing, these summands are lower bounds for the
fractions of total weight. Conversely allocate a unit of weight
subject to those lower bounds and choose both other positions.

\newpage
\begin{theorem}\label{thm:grid3}
For $M\ge2$ the value $G_3(M)$ is $3d/(2d+1)$ with $d$ given below.
\begin{center}
\begin{tabular}{@{}cl@{}}
\toprule
$d$ & Denominators $M$\\
\midrule
0 & 2\\
1 & 3--6, 8\\
2 & 7, 9--18, 20, 23\\
3 & 19, 21, 22, 24--60, 62--66, 68, 70--72, 74, 78, 80, 86\\
4 & 61, 67, 69, 73, 75--77, 79, 81--85, all $M\ge87$\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

\begin{proof}
Write $b=M-1$ and let $f(x)$ be the smallest feasible $z$ for
$(x,b,z)$, returning $M$ if none exists, also for $x=0$.
By \eqref{eq:test} this nonincreasing function is
\[
 f(x)=
 \begin{cases}
 M & 9xb\le M^2,\\[2pt]
 \displaystyle\min\left(M,
 \ceil{\frac{M^2(2M+3(x+b))}{3(9xb-M^2)}}\right)&9xb>M^2.
 \end{cases}
\]
Use $q_0=0$ and $q_{j+1}=f(b-q_j)$ up to the first $M$.
For every initial segment $q_1,\ldots,q_l<M$, the rows
\[
                 (b-q_{j-1},b,q_j),\qquad 1\le j\le l,
\]
give a table on $2l+1$ points. Join the last position of each
row to the first of its successor, using distinct points otherwise.
The joined labels sum to $b$. A segment of length five would
give value $15/11>4/3$, excluded by the preceding four-unit bound.
Consequently the process stops after some $d\le4$ terms below $M$.
Those terms increase strictly by monotonicity of the recursion and
the impossibility of repetition. We have $G_3(M)\ge 3d/(2d+1)$.
If $d=0$, even $(b,b,b)$ is inadmissible and equality follows.

For $d>0$ put $P(x)=|\{j:1\le j\le d,\ q_j\le x\}|$. Score a label by
\[
 S(x)=
 \begin{cases}
 0 & x<q_1,\\
 2d & x\ge q_1,\ x>b-q_1,\\
 P(x)+d-P(b-x)& q_1\le x\le b-q_1.
 \end{cases}
\]
Each label of a feasible triple exceeds $M/3$, since otherwise
its summand in \eqref{eq:test} is at least $1/2$ and each other
summand exceeds $1/4$. Thus $q_1>M/3$, so at any point at most
two labels score positively.
If two do, each is in the third case and the combined score cannot
exceed that for complementary labels $x,b-x$, which is $2d$.
A single label also scores at most $2d$.

On an admissible triple every label is at least $q_1$.
By \eqref{eq:test} the largest is at least $2M/3>b-q_1$ and
scores $2d$. Let the others be $x,y$. Taking $j=P(b-x)$
gives $q_j\le b-x$, with our convention for $q_0$, and hence
\[
             y\ge f(x)\ge f(b-q_j)=q_{j+1}.
\]
Thus $j<d$ and $P(y)\ge P(b-x)+1$. Interchanging $x,y$ gives
the companion inequality. Since $S(x)\ge P(x)+d-P(b-x)$ on used
labels, the row scores at least $4d+2$. Double counting yields the
upper bound in the theorem.

\newpage
For clarity the finite evaluation can be reproduced by this integer
loop. Each printed pair gives the start of a constant range.
\begin{verbatim}
previous = -1
for M in range(2, 123):
    b = M-1
    q = d = 0
    while True:
        x = b-q
        h = 3*(9*x*b-M*M)
        if h <= 0: break
        q = (M*M*(2*M+3*(x+b))+h-1)//h
        if q >= M: break
        d += 1
    if d != previous: print(M, d)
    previous = d
\end{verbatim}
For $M\ge123$, use the path for denominator $61$ with
$(q_1,q_2,q_3,q_4)=(21,30,39,60)$. Round its label fractions upward
to multiples of $1/M$. Every point initially pays at most $60/61$
and gains less than $2/M<1/61$, so the same four rows work.
\end{proof}

Thus the sequence of lower bounds need not be monotone in $M$.
There is monotonicity along multiples, since a feasible rounded
table at denominator $M$ still fits at any multiple of $M$.

\section{Checks and scope}\label{sec:checks}

\subsection{A separate four-position feasibility check}

The implementation of the grid enumeration can also be tested without
using the triple formula. For a list of four labels write
$a\ge b\ge c\ge d$ for the labels divided by $M$.
The corresponding weights may be taken as $u\le v\le w\le z$ by
Section~\ref{sec:construct}. The exact feasibility test is that
at least one of the following inequalities holds, with repeated entries
counted separately.
\begin{align}
 \sum_{\xi\in(a,b,c)}\min\left\{\frac1{1+3\xi},
          \frac{1+1/(7d)}{1+7\xi}\right\}&\le1,\label{eq:fourA}\\
 \sum_{\xi\in(a,b)}\min\left\{\frac{1+1/(3c)}{1+3\xi},
          \frac{1+1/(3c)+1/(3d)}{1+7\xi}\right\}&\le1.\label{eq:fourB}
\end{align}
If $z$ uses all three others, normalize $u+v+w=1$. Then $z\ge1/(7d)$.
At each of the first three positions a choice of two can take the
two others among them, while a choice of three includes $z$. The
respective lower bounds on the position's weight give
\eqref{eq:fourA}. If a minimizing pair is used at $z$, then
$(u+v)/3\le(u+v+w)/7$ gives $w\ge4(u+v)/3$. Thus the pair $u,v$
also minimizes at $w$, using $z\ge w$. Normalize $u+v=1$. Then
$w\ge1/(3c)$ and $z\ge1/(3d)$. Testing a pair with $w$, or testing
all three others, gives \eqref{eq:fourB}. Conversely set $z$ or
both $w,z$ at the indicated lower bounds and distribute the normalized
unit among the remaining positions subject to the displayed minima.
The choices giving those minima still work even if the reconstructed
weights have changed order.

\newpage
\subsection{Files and reproducibility}

The \tree\ in \cite{project} includes
\src{fc/share_program.py}{the grid generator} and
\src{fc/weight_program.py}{the weight generator}.
From that repository root run the following with Python 3.10 or later.
Only the standard library is used.
\begin{verbatim}
python3 -IBS fc/share_program.py | diff -u fc/share_program.txt -
python3 -IBS fc/share_program.py --check-four
python3 -IBS fc/weight_program.py | diff -u fc/weight_program.txt -
python3 -IBS fc/share_program.py --lp 3 61 > share61.lp
python3 -IBS fc/weight_program.py --lp 3 27 > weight27.lp
\end{verbatim}
The first two commands check the triple and quadruple tests against
integer Fourier--Motzkin elimination through $M=18$, including
$20{,}349$ sorted quadruple lists. The first also checks the score
bounds and paths through $M=122$. The third tests the integer
certificates at $B=2,6,26,27$, including the point bounds by dynamic
programming and the flow equalities on the paths. The last two commands
emit example LPs. The price example has 578 row inequalities and the
integer example has 710 row types and $1{,}305$ equalities.
Both example optima equal $4/3$ by Section~\ref{sec:triple}. No floating-point optimum is needed in the proofs.

\paragraph{Formalization.}
The \src{fc/verification.md}{project audit notes} use $r=k-1$.
The Lean files \sid{PetalDeficit} and \sid{StrictFailure} give the
strict-potential implications. \sid{IndependentMean} proves equality
of suprema. The integer approximation \sid{MeanInterval} treats
the value defined by tables. \sid{GridValue} gives the grid comparison
and convergence. The minimum statements are
\texttt{scalar\_minimum} in \sid{ScalarPrice} and
\texttt{finite\_program} in \sid{FinitePrices}. The formal proof uses
an alternative argument with integral multiplicities and compactness.
It takes all lengths and uses upper labels, allowing also label zero
with price zero. The finite set of admissible multiplicity vectors
is specified by existence of a row. The reduction to full length,
right continuity, the network formulation of $L_k(B)$, the enumeration
algorithm and the explicit small-uniformity tests here are written
arguments. The code checks are distinct from the Lean statements.
No complete formal verification of this manuscript is claimed.

\paragraph{Provenance.}
OpenAI Codex developed mathematical arguments and verification code
and generated most of the text in this project of Shenhao Huang.
The manuscript is a research draft without independent human peer review.

\end{document}